\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype,xcolor,fancyhdr}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Beyond the halving scale of exponential Abel transitions},pdfauthor={Etsuo Kato}}
\definecolor{navy}{HTML}{143452}
\newcommand{\shorttitle}{Beyond the halving scale of exponential Abel transitions}
\title{\color{navy}Beyond the halving scale of\\ exponential Abel transitions}
\author{Etsuo Kato}
\date{29 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For a transition between exponential Abel coordinates with unequal parameters, we study the defect $d$ of the unit translation law at its halving width $w$. We obtain a uniform quadratic correction to the exponential profile. It yields a smaller definable width $\tau$ and a Gaussian window of width $g$ whose limiting profile can be tested by additive comparisons. We classify the first surviving term of a fixed finite linear filter under order-dependent smoothness assumptions. In particular, a third difference of the normalized profile has order $X^{-2}$, where $X=B^{-1}$ is the inverse of the second Abel coordinate. A logarithmic leading correction is possible for real data but excluded for rational data.

When the limiting drift is nonconstant, ordinary multiplication is definable exactly when a definable function tends to infinity with vanishing unit increments. In the absence of multiplication, every definable function with vanishing unit increments approaches a one-periodic function uniformly on successive unit intervals. We show directly that the inverse defect applied to the halving width $w(t)$, the smaller width $\tau(t)$ or the Gaussian width $g(t)$ recovers $t-1+o(1)$. We also study separated defect samples over a polynomially bounded o-minimal expansion of the real field. After naming all relations on the samples, we show that the inverse defect sends small positive values in any definable set of empty interior to within $o(1)$ of the sampling times. Whether every unequal analytic transition defines multiplication remains open.
\end{abstract}
\section{Introduction}

How much of ordinary arithmetic can one recover by comparing two coordinates in which iteration acts as translation? For the analytic transitions studied here the comparison already defines the integers \cite{G,T}. The remaining issue is whether it also defines ordinary multiplication on the real line. The defect of the translation law is a natural observable because it can be formed using addition alone. Its rapid decay makes comparisons at distinct integer times difficult. We examine both the local behavior of the defect and the times that can be recovered from its values.

\subsection{Setting and earlier results}

Definability permits real parameters unless otherwise specified.

Let $E_p(x)=e^x-p$ and $E_q(x)=e^x-q$, with real $p\ne q$. Let $A,B$ be $C^2$ Abel coordinates with positive derivatives on open invariant right rays:
\begin{equation*}
A(E_p(x))=A(x)+1,\qquad B(E_q(x))=B(x)+1 .
\end{equation*}
Write $X=B^{-1}$ and $H=A\circ X$ on a common tail. We work in $\mathcal M=(\mathbb R;<,+,H)$ with only the graph of $H$ named. Put
\begin{equation*}
d(t)=|H(t+1)-H(t)-1|,\qquad
2d(t+w(t))=d(t),\quad w(t)>0.
\end{equation*}
The earlier paper \cite[Sections 3--5]{G} proves that $d$ is positive and eventually strictly decreasing to zero, the width is eventually unique, and the unit is uniformly definable without parameters. For the width we use the partial graph on which the positive solution is unique. Likewise, the constructions of the smaller width in Section 3 and the least root in Section 6 need no named cutoff. When an inverse on a particular tail is used in Section 7, a cutoff may be chosen as a parameter.

We use the following further results of \cite{G}. The first estimate, in its full power form, is essential in Sections 5, 7 and 8.

\begin{itemize}
\item For each $\epsilon,M>0$, $\sup_{v\ge\epsilon}d(t+v)/d(t)^M\to0$ \cite[Lemma 3.1]{G}.
\item The drift $H(t)-t$ has a continuous one-periodic limiting profile $P$. If $P$ is nonconstant, $\mathbb Z$ is definable and ordinary multiplication is definable without parameters exactly when there exist definable positive null sequences $a_i,b_j$ whose positive finite quotient limits, as both indices escape, contain an open interval. Parameters are allowed for the sequences \cite[Theorem 2.1]{G}.
\item The first-scale collision law relates $d(s)/d(t)$ to $(s-t)/w(t)$ \cite[Section 6]{G}. For analytic coordinates the nonconstancy needed for the criterion follows from \cite[Theorem 6.6]{T}.
\end{itemize}

\medskip\noindent \textbf{Relation to mixed-base tetration.} Under Hypothesis 2.2, Justus \cite[Lemma 5.3]{J1} bounds successive differences of iterated logarithmic tails with constants independent of the phase. Under Hypotheses 2.2 and 2.4, \cite[Theorem 5.7]{J1} gives a periodic limiting drift for the mixed-base height map. The companion paper \cite[Sections 3 and 6]{J2} studies the induced circle maps and their differentiability. We use the drift estimate of \cite{G} and study the unit-increment defect on shrinking windows.

For this comparison only, let $b,c>1$ denote distinct bases. We write $c$ for the base denoted by $d$ in \cite{J1} to distinguish it from the defect $d(t)$. For each $a\in\{b,c\}$, take a $C^2$ tetration branch $T_a$ on a right ray with $T_a'>0$, $T_a(t+1)=a^{T_a(t)}$ and $T_a(t)\to+\infty$ as $t\to+\infty$. Its inverse $\operatorname{slog}_a$ is then defined on a right ray. Set
\begin{equation*}
p_a=-\log\log a,\qquad \Lambda_a(u)=u\log a-p_a .
\end{equation*}
Then $\Lambda_a(a^u)=E_{p_a}(\Lambda_a(u))$. With $p=p_b$ and $q=p_c$, the corresponding Abel coordinates are $A=\operatorname{slog}_b\circ \Lambda_b^{-1}$ and $B=\operatorname{slog}_c\circ \Lambda_c^{-1}$. Put $F_{b,c}=\operatorname{slog}_b\circ T_c$. The identity $\Lambda_a(u)=\log\log(a^{a^u})$ gives
\begin{equation*}
\Lambda_b^{-1}(\Lambda_c(T_c(t)))=\log_b\!\bigl(\log_b T_c(t+2)\bigr).
\end{equation*}
Applying the Abel equation for $\operatorname{slog}_b$ twice yields, on a common tail,
\begin{equation*}
H(t)=F_{b,c}(t+2)-2,\qquad
d(t)=|F_{b,c}(t+3)-F_{b,c}(t+2)-1|.
\end{equation*}
Thus for these coordinates the defect and its halving width agree with those of $F_{b,c}$ at height $t+2$. Whenever the phase law of \cite{J1} applies, the integer shift preserves the phase, so $P$ is precisely the periodic extension of $\Phi_{b,c}$, including its mean.

All quotients, logarithms, derivatives and real scalar products in asymptotic statements are external analysis unless a definition in the additive language is explicitly supplied. In particular $X$ is not a named function.

\subsection{Two questions about the halving profile}

Write $x=X(t)$ and $\ell=\log 2$. The normalized profile
\begin{equation*}
G_t(u)=2^u\,d(t+uw(t))/d(t)
\end{equation*}
is exactly one at $u=0,1$ and tends to one at every fixed $u$. Theorem 1 identifies its first correction, $\ell^2u(1-u)/(2x)$. This leads to two questions.

\begin{itemize}
\item \textbf{What survives cancellation of both the constant and the quadratic correction?} For the third difference $G_t(0)-3G_t(1)+3G_t(2)-G_t(3)$, Section 5 gives the leading term $\ell^3(1-3\ell)/x^2$ under $C^3$ regularity. Theorem 5 treats general finite filters. For the first two orders, the $C^2$ hypotheses already suffice.
\item \textbf{Can one detect the Gaussian limit without multiplying a variable by $w(t)$?} Theorem 7 constructs a width asymptotic to $w(t)\sqrt{x}$ and gives additive comparisons at every positive rational level. This does not require a definable map $(t,u)\mapsto uw(t)$.
\end{itemize}

Sections 3--4 use a cancellation at $u=2$ to test for multiplication on a smaller window. Sections 7--8 turn to the time axis itself. Theorem 11 gives a criterion in terms of slow clocks, and Theorem 13 limits what one can obtain by applying the inverse defect to values derived from separated samples.

\section{A second-order law}

\medskip\noindent \textbf{Theorem 1.} For any fixed $K_0>0$, uniformly on $|u|\le K_0\sqrt{x}$ as $t\to\infty$,
\begin{equation*}
\log\frac{d(t+u w(t))}{d(t)}
=-\ell u+\frac{\ell^2}{2x}u(1-u)
   +o\left(\frac{|u|+u^2}{x}\right). \tag{1}
\end{equation*}
At zero the error is identically zero. In particular for fixed $u$,
\begin{equation*}
x\left(2^u\frac{d(t+u w(t))}{d(t)}-1\right)
\longrightarrow \tfrac12\ell^2u(1-u).
\end{equation*}
For any real $u=u(t)$ with $u/\sqrt{x}\to v$,
\begin{equation*}
2^u\,d(t+u w(t))/d(t)\longrightarrow
\exp(-\ell^2v^2/2).
\end{equation*}
The growing-window limit describes an analytic scale. It does not assert that the variable shift $u w(t)$ is a definable operation.

\subsection{Logarithmic derivatives}

Put $J_A=A''/A'$ and define $J_B$ similarly. The Abel equations give
\begin{equation*}
J_A(E_p(y))=e^{-y}(J_A(y)-1).
\end{equation*}
On a late compact fundamental interval $J_A$ is bounded. Successive images cover a tail and $e^{-y}\le1/2$ there, so the bound propagates after increasing it to at least one. The recurrence then gives $J_A(y)=O(1/y)$ and a second substitution gives $yJ_A(y)\to-1$. The proof for $B$ is identical. Also $B'(y)=O(1/y)$, by bounding $B'$ on successive images and applying the first derivative recurrence.

Let $D(x)=|A(e^x-q)-A(e^x-p)|$ so $d(t)=D(X(t))$. Integrating $A'$ between the two arguments shows that $D'/D$ is a weighted average of $e^x J_A(e^x+v)$ for $v$ between $-p$ and $-q$, with positive weights proportional to $A'(e^x+v)$. Write $y=\log(e^x+v+p)=x+O(e^{-x})$. Uniformly in these bounded $v$,
\begin{equation*}
e^x J_A(e^x+v)=e^{x-y}(J_A(y)-1)=-1-1/x+o(1/x).
\end{equation*}
Consequently
\begin{equation*}
(\log D)'(x)=-1-1/x+o(1/x),\qquad
(\log B')'(x)=-1/x+o(1/x). \tag{2}
\end{equation*}
No third derivative is used.

\subsection{Inverting the local clock}

For $|z|\le C\sqrt{x}$ with fixed $C$, put
\begin{equation*}
F_x(z)=\log D(x+z)-\log D(x),\qquad
V_x(z)=\frac{B(x+z)-B(x)}{B'(x)} .
\end{equation*}
Equation (2) applies uniformly throughout this range because $(x+z)/x\to1$ uniformly. Integration gives
\begin{equation*}
F_x(z)=-(1+1/x)z+o(|z|/x),\qquad
V_x(z)=z-\frac{z^2}{2x}+o(z^2/x). \tag{3}
\end{equation*}
For the second identity integrate the log derivative of $B'$ first, exponentiate to obtain $B'(x+y)/B'(x)=1-y/x+o(|y|/x)$, then integrate once more. All remainders vanish at zero and the bounds are uniform on the punctured range.

Let $z_u=X(t+u w(t))-x$. Since $F_x(z_1)=-\ell$, the first estimate in (2) gives $-F_x'(z)\ge1/2$ for all $z\ge0$ and large $x$, so $z_1\le2\ell$. Equation (3) yields
\begin{equation*}
z_1=\ell-\ell/x+o(1/x),\qquad
\frac{w(t)}{B'(x)}=V_x(z_1)
=\ell-\frac{\ell+\ell^2/2}{x}+o(1/x). \tag{4}
\end{equation*}
For $|u|\le K_0\sqrt x$, the shift stays in the domain by (4) and $B'(x)=O(1/x)$. The equation $V_x(z_u)=u V_x(z_1)$ and monotonicity bracket $z_u$ in $[-C\sqrt x,C\sqrt x]$ for sufficiently large fixed $C$. Since $V_x(z)/z\to1$ uniformly, $z_u=\ell u+o(|u|)$. Substituting this approximation in the quadratic term gives
\begin{equation*}
z_u=\ell u-\frac{(\ell+\ell^2/2)u}{x}
+\frac{\ell^2u^2}{2x}+o((|u|+u^2)/x).
\end{equation*}
Now $F_x(z_u)$ in (3) gives (1). Exponentiation on bounded windows and evaluation on the growing window prove the two limits.\unskip\nobreak\hfill\ensuremath{\square}

\section{Definable cancellation and a smaller width}

Define on a tail
\begin{equation*}
e(t)=d(t)-4d(t+2w(t)).
\end{equation*}
\medskip\noindent \textbf{Proposition 2.} Eventually $0<e(t)<d(t)$, and the equation
\begin{equation*}
d(t)-d(t+\tau(t))=e(t),\qquad \tau(t)>0 \tag{5}
\end{equation*}
has a unique solution. Both $e$ and $\tau$ are definable without parameters in $\mathcal M$. Moreover
\begin{equation*}
\frac{e(t)}{d(t)}\sim\frac{\ell^2}{X(t)},\qquad
\frac{\tau(t)}{w(t)}\sim\frac{\ell}{X(t)},\qquad
\tau(t)\sim\ell\frac{w(t)^2}{w(t-1)} . \tag{6}
\end{equation*}
\medskip\noindent \emph{Proof.} In Theorem 1 take $u=2$. The first equivalence and the sign follow. Existence and uniqueness follow by strict decrease and continuity. Only integer multiples, additions and differences and a unique solution are required.

Write $z=X(t+\tau)-x$. By (5), $F_x(z)=\log(1-e(t)/d(t))\sim-\ell^2/x$. By (2), $z\sim\ell^2/x$. Equations (3) and (4) give $\tau/w\sim\ell/x$. Finally $B'(X(t))/B'(X(t-1))=1/(X(t)+q)$ by the Abel equation. Applying (4) at $t$ and $t-1$ gives the last equivalence.\unskip\nobreak\hfill\ensuremath{\square}

The last formula suggests an expression involving a product and a quotient. Equation (5) is the additive construction that replaces this expression.

\medskip\noindent \textbf{Proposition 3 (linear collision law).} For $s,t\to\infty$ and any real $c$,
\begin{equation*}
\frac{d(t)-d(s)}{e(t)}\to c
\quad\Longleftrightarrow\quad
\frac{s-t}{\tau(t)}\to c . \tag{7}
\end{equation*}
\medskip\noindent \emph{Proof.} Put $z=X(s)-x$ and $b_x=\ell^2/x$. If the first quotient is bounded then $D(x+z)/D(x)=1+O(b_x)$. Since both endpoints tend to infinity, (2) forces $z=O(b_x)$. Conversely, if the second quotient is bounded then $s-t=O(B'(x)b_x)$ by (4) and (6). Bracket $z$ between $\pm C b_x$ using monotonicity and (3). In either case, uniformly for $|z|=O(b_x)$,
\begin{equation*}
\frac{1-\exp(F_x(z))}{e(t)/d(t)}=\frac{z}{b_x}+o(1),
\qquad
\frac{B(x+z)-B(x)}{\tau(t)}=\frac{z}{b_x}+o(1).
\end{equation*}
This proves both implications including negative and zero limits.\unskip\nobreak\hfill\ensuremath{\square}

\section{What a smaller-scale test requires}

\medskip\noindent \textbf{Theorem 4.} Assume $P$ is nonconstant. Ordinary real multiplication is definable without parameters if and only if there exists a definable sequence $s_i$ on the nonnegative integers, with real parameters allowed, such that for $t_i=i+n_0$ on a sufficiently late integer tail,
\begin{equation*}
t_i<s_i\le t_i+\tau(t_i)
\end{equation*}
and the cluster set of $(s_i-t_i)/\tau(t_i)$ contains a nonempty open interval.

\medskip\noindent \emph{Proof.} Given the sequence, $a_i=e(t_i)$ and $b_i=d(t_i)-d(s_i)$ are definable positive null sequences. By (7) the subsequential limits of $b_i/a_i$ contain an open interval in $(0,1)$. Each such limit is also a limit of $b_j/a_i$ with both indices tending to infinity, by taking $j=i$ along the same subsequence. Thus \cite[Theorem 2.1]{G} applies. Conversely, with multiplication available, for $j^2\le i<(j+1)^2$ put $v_i=(i-j^2+1)/(2j+1)$. This is a definable sequence in $(0,1]$ whose cluster set is $[0,1]$. Take $s_i=t_i+v_i\tau(t_i)$.\unskip\nobreak\hfill\ensuremath{\square}

The construction using $v_i$ presupposes multiplication. An independent construction of the displacements in the additive language would establish multiplication by the other implication. The window here has width $o(w(t))$, refining \cite[Corollary 6.3]{G}. For example, if $d(t_i)-d(s_i)=c_i e(t_i)$ with $c_i$ chosen from a fixed finite subset of $(0,1]$, (7) confines the normalized displacement limits to that same finite set.

\section{Classification of fixed finite filters}

Begin with $C^2$ coordinates. Fixed real offsets and coefficients are external data. Rational data give additive definitions. Combine repeated offsets and discard zero terms. For a nonempty list of $N_f$ distinct real offsets define
\begin{equation*}
R(t)=\sum_j c_j d(t+u_jw(t)),\qquad M_k=\sum_j c_j2^{-u_j}u_j^k.
\end{equation*}
Define the functional $L(f)=\sum_j c_j2^{-u_j}f(u_j)$ and $Q_k(u)=u^k-u$ for $k\ge2$. The use of $Q_k$ is essential since the profile is pinned at 0 and 1.

Theorem 1 immediately gives the $C^2$ expansion
\begin{equation*}
\frac{R(t)}{d(t)}=M_0+\frac{\ell^2}{2x}(M_1-M_2)+o(x^{-1}).
\end{equation*}
For $M_0=0$ and $M_2\ne M_1$ this already identifies the leading term. If both displayed coefficients vanish, the higher powers of $u$ must be considered modulo the endpoint constraints $G_t(0)=G_t(1)=1$.

When $M_0=0$, let $r$ be the least $k\ge2$ such that $M_k\ne M_1$, if such a $k$ exists. In this case put $m=\lceil r/2\rceil$.

\medskip\noindent \textbf{Theorem 5.} Assume the coordinates are $C^2$, and $C^{m+1}$ when $r$ exists. If $M_0\ne0$, then $R/d\to M_0$. If $M_0=0$ and no $r$ exists, the filter vanishes identically on a tail. In the remaining case set $\alpha_2=-\ell^2/2$, $\alpha_3=-\ell^3/6$ and put
\begin{equation*}
U=\frac{\alpha_2^m}{m!}L(Q_2^m).
\end{equation*}
Put $V=0$ for $m=1$, and for $m\ge2$ put
\begin{equation*}
V=\frac{\alpha_3 \alpha_2^{m-2}}{(m-2)!}L(Q_3 Q_2^{m-2}).
\end{equation*}
Then
\begin{equation*}
\frac{R(t)}{d(t)}
=x^{-m}\left[U+V+\frac{mU+(m+1)V}{\log x}
+o(1/\log x)\right]. \tag{8}
\end{equation*}
If $U+V=0$, then $V\ne0$ and the leading coefficient at order $x^{-m}/\log x$ is $V$. In particular the only exact cancellations are multiples of the halving identity, after combining repeated offsets.

\medskip\noindent \emph{Proof.} The case $M_0\ne0$ follows from Theorem 1. We give the moment reduction first and complete the proof in Sections 5.1--5.2. If $M_0=0$, subtract from the weighted atomic measure defining $L$ the measure $M_1(\delta_1-\delta_0)$. The new measure annihilates constants and linear functions, and its $k$th moment for $k\ge2$ is $M_k-M_1$. Its support has size at most $N_f+2$, so the Vandermonde determinant detects any nonzero measure by degree $N_f+1$. The subtracted measure annihilates the normalized function $2^u d(t+uw)/d(t)$ exactly. In particular if $r$ exists, $L$ annihilates every polynomial of degree $<r$ vanishing at 0 and 1. If $r=2m$, then $U\ne0$ and $V=0$. If $r=2m-1\ge3$, then $V\ne0$ by monicity. This proves the nondegeneracy assertions once (8) is established.

\subsection{Finite regularity at the last Taylor coefficient}

Let $h=1/\log x$. For $C=A,B$ of parameter $c=p,q$, put $J_C=C''/C'$. We claim, for $0\le j\le m-1$,
\begin{equation*}
J_C^{(j)}(x)=(-1)^{j+1}j!\,x^{-j-1}(1+h+o(h)). \tag{9}
\end{equation*}
First obtain $O(x^{-j-1})$ by induction. For $j=0$, substitute $yJ_C(y)\to-1$ from Section 2.1 into the recurrence below with $y=\log(x+c)$ to get (9). For $j>0$ differentiate
$J_C(x)=(J_C(\log(x+c))-1)/(x+c)$.
After multiplication by $(x+c)^{j+1}$ the result is
\begin{equation*}
(-1)^j j!(J_C(y)-1)+\sum_{i=1}^j b_{ji}J_C^{(i)}(y),
\qquad y=\log(x+c),\quad b_{jj}=1
\end{equation*}
with fixed constants. The lower orders are bounded. The highest term contracts on successive fundamental intervals, giving boundedness and then the claimed order. Now $J_C(y)=-h+o(h)$ by Section 2 and all differentiated inner terms are $O(h^2)$. This proves (9), also uniformly on bounded translates.

For $z(u)=X(t+uw(t))$ on any fixed bounded window containing 0 and 1, $z=x+O(1)$ and $z'=\ell+O(x^{-1})$ by (3)--(4) and $z'=w/B'(z)$. Write $J=J_B$. Then
\begin{equation*}
z''=-J(z)(z')^2,\qquad z^{(3)}=(2J(z)^2-J'(z))(z')^3
\end{equation*}
when the derivatives exist. More generally $z^{(k)}=(z')^k P_k(z)$ with $P_1=1$ and $P_{k+1}=P_k'-kJP_k$. Each monomial in $P_k$ has weight $k-1$ assigning $J^{(i)}$ weight $i+1$. Hence $z^{(k)}=O(x^{1-k})$ through order $m+1$, and by (9) the oscillation of $z^{(m+1)}$ is $o(hx^{-m})$: each product has an expansion $x^{-m}(c_0+c_1h+o(h))$ with constants independent of $u$.

It suffices to approximate $\log D(y)$ \textbf{in value} by $f(y)=-y+\log A'(y)+\log|p-q|$. Indeed the Abel derivative equation and $J_A=O(1/y)$ give $A'(e^y+v)=e^{-y}A'(y)(1+O(e^{-y}))$ uniformly over the fixed integration interval of Section 2.1. Thus the error is $O(e^{-y})$. Now $f'=-1+J_A$ and $f^{(j)}=J_A^{(j-1)}$ for $2\le j\le m$. By (9) the oscillation of $f^{(m)}$ on bounded translates is $o(hx^{-m})$, also for $m=1$.

Taylor expand $z$ through degree $m+1$ at zero and $f$ through degree $m$ at $x$. The integral remainder after subtracting the highest constant derivative is bounded by its oscillation times a bounded factor, giving error $o(hx^{-m})$ in both expansions. Substitution preserves this accuracy since $f'$ is bounded. In the nonlinear terms of degree $j\ge2$ in $z-x$, each resulting power $u^k$ has coefficient $O(x^{-j}x^{j-k})=O(x^{-k})$. Discard powers above $m+1$. The resulting coefficients $a_k$ of $u^k$ in the approximation to $\log D(z(u))-\log D(x)$ satisfy
\begin{equation*}
a_k=O(x^{1-k}),\qquad
a_2=\alpha_2 x^{-1}(1+h+o(h)),\qquad
a_3=\alpha_3 x^{-2}(1+3h+o(h))
\end{equation*}
for $2\le k\le m+1$, with the last formula only for $m\ge2$. Indeed only $f'(x)z^{(k)}(0)/k!$ matters at this precision for $k=2,3$, and $2J^2-J'=x^{-2}(1+3h+o(h))$ when $m\ge2$.

\subsection{The two surviving monomials}

Use the value at $u=1$ to eliminate the linear coefficient. On a bounded window containing all offsets and 1,
\begin{equation*}
\log\left(2^u d(t+uw)/d(t)\right)=
\sum_{k=2}^{m+1}a_k Q_k(u)+o(hx^{-m}).
\end{equation*}
In the exponential expansion give $a_k$ weight $k-1$. Terms of weight greater than $m$ contribute $O(x^{-m-1})$ by ordinary Taylor expansion through power $m$. Weight $j>0$ has degree at most $2j$ and vanishes at 0 and 1. Hence weights below $m$ disappear under $L$, including the constant. At weight $m$ only products of degree at least $2m-1$ can contribute. These are $a_2^m Q_2^m/m!$ and, when $m\ge2$, $a_3a_2^{m-2}Q_3Q_2^{m-2}/(m-2)!$. The coefficients above give (8).\unskip\nobreak\hfill\ensuremath{\square}

\subsection{Examples and separated times}

\medskip\noindent \textbf{Third difference.} For $u_j=j$, $c_j=2^j(-1)^j\binom3j$, $0\le j\le3$, the moments through degree two vanish and $M_3=-6$, $M_4=-36$. Hence $L(Q_2^2)=-24$, $L(Q_3)=-6$, and (8) gives $U=-3\ell^4$, $V=\ell^3$. Thus
\begin{equation*}
d(t)-6d(t+w)+12d(t+2w)-8d(t+3w)
\sim \ell^3(1-3\ell)\,d(t)/x^2 .
\end{equation*}
The coefficient is negative since $3\ell>1$. Here $m=2$, so $C^3$ suffices.

\medskip\noindent \textbf{Rational data.} If the offsets are rational and the coefficients algebraic, the logarithmic leading order cannot occur. Indeed $U+V=0$ would imply $m\ge2$, $U,V\ne0$ and
\begin{equation*}
\ell=\frac{2m(m-1)}{3}\frac{L(Q_3Q_2^{m-2})}{L(Q_2^m)} .
\end{equation*}
The right side is algebraic, contradicting the Hermite--Lindemann theorem since $\exp(\ell)=2$.

\medskip\noindent \textbf{Real data.} Take nodes $0,1,2,\lambda$ with $\lambda=4/(3\ell)-1\approx0.9236$ (the four nodes are distinct by transcendence of $\ell$) and $c_j=2^{u_j}/\prod_{i\ne j}(u_j-u_i)$. By polynomial interpolation $L$ extracts the cubic coefficient of the interpolant. Thus $M_0=M_1=M_2=0$, $M_3=1$ and $M_4=3+\lambda$ by subtracting the monic node polynomial from $u^4$. Hence $U=\ell^4(1+\lambda)/8=-V$ and $R\sim-\ell^3d/(6x^2\log x)$. This example is an external asymptotic statement.

\medskip\noindent \textbf{Corollary 6.} Consider a fixed finite menu of filters satisfying Theorem 5 on a common increasing time sequence with gaps bounded below by a positive constant. Discard exact identities. Group filters by $(m,\epsilon)$ for leading scale $d(t)x^{-m}(\log x)^{-\epsilon}$, with $\epsilon=0,1$ and $(0,0)$ for $M_0\ne0$. As both indices tend to infinity, the set of positive finite limits of $|R_i(t_n)|/|R_j(t_k)|$ is precisely the finite set of absolute ratios of leading constants within each group. This includes equal filters. In particular the orders zero and one give the ratios of the nonzero $M_0$ and of the nonzero $M_1-M_2$, respectively, with $M_0=0$ in the latter group.

Indeed for distinct times $s>t$ with a fixed minimum gap, $d(s)=o(d(t)^2)$ by \cite[Lemma 3.1]{G}, while $x^m\log x\,d(t)\to0$ for all fixed $m$. At equal times compare (8) or the $M_0$ term. For varying filter choices pass to a subsequence with fixed choices and a fixed ordering of the times. Each indicated ratio is attained on the diagonal $n=k$.\unskip\nobreak\hfill\ensuremath{\square}

Corollary 6 concerns a fixed finite family of linear filters. It does not constrain all sequences definable from the full transition.

\section{An additive Gaussian window}

Return to $C^2$. Choose a rational interior point $a_0$ with $H''(a_0)\ne0$, possible by \cite[Proposition 1.2]{G} or simply because an affine transition on the whole ray would have constant defect. Use the additive observable
\begin{equation*}
K(b,c)=|H(a_0+b+c)-H(a_0+b)-H(a_0+c)+H(a_0)|.
\end{equation*}
For small positive arguments this is strictly increasing in each argument and
$K(b,c)=|H''(a_0)|bc(1+o(1))$ uniformly as $\max(b,c)\to0$, by double integration. The choice of rational anchor is per transition and uses no real parameters.

\medskip\noindent \textbf{Theorem 7 (Gaussian comparisons).} Define $g(t)$ as the least positive solution of
\begin{equation*}
K(g,g)=K(w(t),w(t-1)).
\end{equation*}
\medskip\noindent \textbf{(a) Symmetric window.} This solution exists for all sufficiently large $t$, satisfies $g(t)\sim w(t)\sqrt{x}$ and tends to zero. For each fixed $C>0$, uniformly for $|s|\le Cg(t)$,
\begin{equation*}
\frac{K(d(t+s),d(t-s))}{K(d(t),d(t))}
=\exp\left(-\ell^2(s/g(t))^2\right)+o(1). \tag{10}
\end{equation*}
\medskip\noindent \textbf{(b) One-sided window.} Suppose $s/g(t)\to v\in\mathbb R$. Put
\begin{equation*}
K_1=K(d(t+s),d(t)),\qquad K_2=K(d(t+s/2),d(t+s/2)).
\end{equation*}
Then
\begin{equation*}
\frac{K_1}{K_2}\to\exp(-\ell^2v^2/4),\qquad
\frac{K(K_1,K_1)}{K(K_2,K_2)}\to\exp(-\ell^2v^2/2).
\end{equation*}
\medskip\noindent \textbf{(c) Variable levels.} Under the hypotheses of (b), let $I\subset(0,\infty)$ be a compact interval such that $H''(a_0+y)$ has constant nonzero sign on $0\le y\le\max I$. Set $\vartheta(z)=|H'(a_0+z)-H'(a_0)|$. Then $\vartheta$ is strictly increasing on $I$. For each fixed positive rational $q_0$ and each fixed $z\in I$, the sign of
\begin{equation*}
K(z,K_2)-q_0K_1
\end{equation*}
eventually agrees with that of $\vartheta(z)-q_0\exp(-\ell^2v^2/4)$ whenever this latter difference is nonzero.

\medskip\noindent \emph{Proof of (a).} The root lies between $w(t)$ and $w(t-1)$ by continuity and local strict monotonicity. Both widths vanish, so the double integral estimate gives $g^2\sim w(t)w(t-1)$. Equation (4) and the Abel recurrence give $w(t-1)/w(t)\sim x$. Thus $g(t)\sim w(t)\sqrt{x}$ and $g(t)\to0$. Add the expansions of Theorem 1 at $u=s/w(t)$ and $-u$. The linear terms cancel and the remaining logarithm is $-\ell^2u^2/x+o(1)$ uniformly. Both shifted defects vanish uniformly since $g\to0$. Applying the double integral estimate again gives (10).

\medskip\noindent \emph{Proof of (b).} Write $b=d(t+s)$, $c=d(t)$ and $r=d(t+s/2)$. Since $u=s/w(t)$ satisfies $u/\sqrt{x}\to v$, subtracting twice (1) at $u/2$ from (1) at $u$ gives
\begin{equation*}
\log\frac{bc}{r^2}=-\frac{\ell^2u^2}{4x}+o(1)\to-\frac{\ell^2v^2}{4}.
\end{equation*}
All three defects tend to zero. Consequently $K_1/K_2\sim bc/r^2$. A second application of the estimate for $K$ squares the ratio asymptotically.

\medskip\noindent \emph{Proof of (c).} The sign of $H''$ gives strict increase of $\vartheta$. For $\sigma>0$ sufficiently small,
\begin{equation*}
\frac{K(z,\sigma)}{\sigma}
=\left|\frac{1}{\sigma}\int_0^\sigma
\bigl(H'(a_0+z+y)-H'(a_0+y)\bigr)\,dy\right|.
\end{equation*}
Uniform continuity of $H'$ on a compact interval gives convergence to $\vartheta(z)$ uniformly for $z\in I$ as $\sigma\downarrow0$. Since $K_2>0$ eventually and $K_2\to0$, part (b) yields
\begin{equation*}
\frac{K(z,K_2)-q_0K_1}{K_2}
=\vartheta(z)-q_0\exp(-\ell^2v^2/4)+o(1)
\end{equation*}
uniformly in $z\in I$. This proves the sign assertion.\unskip\nobreak\hfill\ensuremath{\square}

Every comparison of the ratios in (a) and (b) with a fixed positive rational uses only order and addition on the definable quantities. In (c) the variable $z$ enters as an argument of $K$. The definition never uses multiplication by $z$, a variable multiple of $w(t)$, or a derivative of $H$.

\section{Slow clocks and periodic limits}

Write $\Delta F(t)=F(t+1)-F(t)$ and use the same notation on sequences indexed by $\mathbb N=\{0,1,\dots\}$. An expansion of the real ordered additive group is of type A if it defines no set dense in a nonempty open interval with a definable ordering of type $\omega$ \cite{HW}. Thus in a type A expansion defining the integers, the image of a definable map on a definable subset of $\mathbb N^k$ cannot be dense in any interval. Order tuples by sum and then lexicographically, and take the first representative of each value.

The growth dichotomy of Miller and Starchenko \cite{MS} gives, in its non-field alternative for o-minimal ordered groups, approximation of unary functions by additive maps up to a convergent difference. Here the integers are definable, excluding o-minimality. The following elementary argument gives rational slopes under a difference hypothesis. It complements the quotient test \cite[Theorem 2.1]{G} and the width-normalized displacement test \cite[Corollary 6.3]{G} by using unnormalized increments on the original time axis.

\medskip\noindent \textbf{Proposition 8.} In any type A expansion defining $\mathbb Z$, every definable real sequence with $\Delta y_n\to0$ converges to a finite limit. If $\Delta^2 y_n\to0$, then $y_n=rn+c+o(1)$ for some $r\in\mathbb Q$, $c\in\mathbb R$.

\medskip\noindent \emph{Proof.} If $\Delta y_n\to0$ and the extended liminf and limsup differ, every point strictly between them is approached along crossings with vanishing overshoot. This contradicts the absence of a definable sequence dense in an interval. If both equal the same infinity, apply the same crossing argument to integer translates of any fixed point in $(0,1)$, using $-y_n$ if necessary. The definable fractional parts would be dense. This proves the first assertion.

Apply that assertion to $\Delta y_n$ to get a finite limit $r$. If $r$ is irrational, the fractional parts of $y_n$ are dense. Indeed for every $\epsilon>0$ a finite initial segment of the irrational rotation is an $\epsilon$-net on the circle, by the elementary pigeonhole argument giving a nonzero step within $\epsilon$ of an integer and taking enough multiples of that step. Every sufficiently late block of this fixed length follows a translate of the net to within $\epsilon$, by convergence of the increments. In type A this is impossible. For rational $r$ the sequence $y_n-rn$ is definable using addition, so the first assertion completes the proof.\unskip\nobreak\hfill\ensuremath{\square}

\medskip\noindent \textbf{Theorem 9 (uniform periodic limit).} In the same general setting let $F$ be definable on a real tail.

\begin{itemize}
\item If $\Delta F(t)\to0$, then $F(t)=P_F(t)+o(1)$ for a definable one-periodic $P_F$, continuous if $F$ is continuous.
\item If $F$ is continuous and $\Delta^2 F(t)\to0$, then $F(t)=rt+P_F(t)+o(1)$ for some rational $r$ and a continuous definable one-periodic $P_F$.
\end{itemize}

In both conclusions the error tends uniformly to zero over each successive unit interval.

\medskip\noindent \emph{Proof.} Put $f_n(u)=F(n+u)$ on $[0,1]$. If $\Delta F\to0$, then $\|f_{n+1}-f_n\|_\infty\to0$. For late integers $n,m$ the distances
\begin{equation*}
\rho_{n,m}=\sup_{0\le u\le1}|f_m(u)-f_n(u)|
\end{equation*}
form a definable array. These suprema are finite by telescoping finitely many uniformly bounded increments, even when the individual functions are unbounded on a unit interval. Suprema of nonempty bounded sets are definable by the least-upper-bound formula. If $(f_n)$ were not uniformly Cauchy, some $\delta>0$ would admit arbitrarily late pairs $n<m$ with $\rho_{n,m}>\delta$. For each such pair the row from $\rho_{n,n}=0$ to $\rho_{n,m}$ crosses every intermediate level with overshoot at most $\sup_{k\ge n}\|f_{k+1}-f_k\|_\infty$. The array would be dense in $(0,\delta)$, impossible in type A. Completeness gives pointwise limits, and the uniform Cauchy bound passes to the limit in one index, proving uniform convergence. The limit has matching endpoint values and is continuous when the translates are continuous. Its periodic extension is definable by the first-order limit condition along integer translates.

For the second assertion apply the first to $\Delta F$. At each fixed $u$, Proposition 8 applied to $F(n+u)$ gives a rational limiting increment. The continuous periodic limit of $\Delta F$ is therefore constant by connectedness. Subtract $rt$, where $r$ is this constant. Rational scaling is definable using addition, so the first assertion applies to $F(t)-rt$.\unskip\nobreak\hfill\ensuremath{\square}

\medskip\noindent \textbf{Corollary 10.} Under the type A and integer hypotheses, if $F$ is $C^1$ on a tail and
$\sup_{0\le u\le1}|F'(t+u)-F'(t)|\to0$,
then $F(t)=rt+c+o(1)$ and $F'(t)\to r\in\mathbb Q$. Indeed $\Delta^2F(t)\to0$ by integration. On each unit interval the derivative is uniformly close to its mean, which tends to $r$ by Theorem 9. Integration on partial unit intervals makes $P_F$ constant. The hypothesis follows from $F''(t)\to0$ when the second derivative exists.\unskip\nobreak\hfill\ensuremath{\square}

\medskip\noindent \textbf{Example (the transition itself).} Since $|\Delta H(t)-1|=d(t)\to0$, we have $\Delta^2H(t)\to0$. The expansion $H(t)=t+P(t)+o(1)$ from \cite[Lemma 3.1]{G} exhibits exactly the form in Theorem 9 with slope one, independently of the type of the structure. If $P(u_1)\ne P(u_2)$, the sequences $H(n+u_i)-(n+u_i)$ converge to different limits. Thus no constant can replace the periodic term in this expansion. In particular $H$ cannot satisfy the derivative condition in Corollary 10: that condition and $\Delta H\to1$ would force $H'\to1$ uniformly on late unit intervals, making $H(n+u)-H(n)\to u$ and hence $P(u)=P(0)$. This observation does not assume the existence of a type A analytic transition.

\medskip\noindent \textbf{Theorem 11 (slow clocks).} Return to $C^2$ Abel transitions with nonconstant drift, including the analytic case by \cite[Theorem 6.6]{T}. The following are equivalent.

\begin{itemize}
\item[(i)] Ordinary multiplication is definable without parameters.
\item[(ii)] A definable function $F$ on a real tail tends to $+\infty$ and satisfies $\Delta F(t)\to0$.
\item[(iii)] A definable sequence tends to $+\infty$ and has vanishing first differences.
\item[(iv)] Some definable sequence with vanishing first differences fails to converge to a finite limit.
\item[(v)] Some definable sequence with vanishing second differences fails to have the rational affine form of Proposition 8.
\item[(vi)] Some continuous definable $F$ on a tail has $\Delta F\to0$ but fails to approach a continuous one-periodic function.
\end{itemize}

\medskip\noindent \emph{Proof.} By \cite[Proposition 1.2]{G} the integers are parameter-free definable and failure of type A is equivalent here to definability of multiplication. Parameters in a definition of multiplication can be removed: quantify over parameter tuples giving an ordered field with the given addition, order and unit. All such operations agree on rational pairs and hence by continuity everywhere. Thus the equivalence also holds if parameters are allowed in (i).

With multiplication, $F(t)=\sqrt t$ proves (ii) and (vi), since continuous periodic functions are bounded. Restriction to late integers gives (ii) $\Rightarrow$ (iii) $\Rightarrow$ (iv) $\Rightarrow$ (v), since a rational affine approximation in (iv) would have slope zero. Proposition 8 excludes (v) in type A, and Theorem 9 excludes (vi) there.\unskip\nobreak\hfill\ensuremath{\square}

In particular no regularity or monotonicity assumption on the clock in (ii) is necessary. Conversely, if any such clock exists one can choose a parameter-free, analytic, strictly increasing and concave one by (i).

\medskip\noindent \textbf{An irrational limiting increment.} Under the hypotheses of Theorem 11, a single definable sequence with $\Delta y_n\to\alpha\in\mathbb R\setminus\mathbb Q$ suffices to define multiplication. Indeed $\Delta^2y_n\to0$, whereas $y_n=rn+c+o(1)$ would imply $\Delta y_n\to r$. Thus condition (v) holds.

\medskip\noindent \textbf{A uniform test without continuity.} Equivalently, multiplication is definable if and only if some definable $F$ with $\Delta F\to0$ satisfies
\begin{equation*}
\exists\delta>0\ \forall N\in\mathbb N\ \exists m>n\ge N,\ u\in[0,1]:
\quad |F(m+u)-F(n+u)|>\delta ,
\end{equation*}
where $m,n$ are integers in the tail. Theorem 9 rules this out in type A, and $\sqrt t$ witnesses it with multiplication. Thus the phase may be chosen separately for each pair. The test can even require bounded $F$: with multiplication take $F(t)=\operatorname{dist}(\sqrt t,\mathbb Z)$, whose unit increments vanish by the Lipschitz inequality for distance. At $t=j^2$ and $t=j^2+j$ its values approach 0 and $1/2$ respectively.

\subsection{Testing a small input to the inverse defect}

With $t_n=n+n_0$ for a sufficiently late integer $n_0$, $d(t_n)$, $w(t_n)$, $\tau(t_n)$ and $g(t_n)$ all tend to zero. The transition satisfies $H(t_n)=n+n_0+P(0)+o(1)$. These examples have the form of Proposition 8. Even the continuous inverse of a rapidly decreasing scale needs an appropriate input. For example $d^{-1}(d(t)^2)$, interpreted externally, lies between $t$ and $t+\epsilon$ eventually for every $\epsilon>0$ by \cite[Lemma 3.1]{G}. The same bound holds for the genuinely definable $d^{-1}(K(d(t),d(t)))$. Thus squaring a defect by this method changes time by $o(1)$.

There is a precise test using a single positive definable sequence $b_n\to0$. Ordinary multiplication is definable if and only if such a sequence exists with
\begin{equation*}
\forall \epsilon>0,\qquad
d(d^{-1}(b_n)+\epsilon)< b_{n+1} <
d(d^{-1}(b_n)-\epsilon)
\quad\text{eventually}. \tag{11}
\end{equation*}
Indeed the inverse tends to infinity and (11) says its successive increments vanish. Conversely take $b_n=d(\sqrt n)$ on a tail when multiplication is available. The quantifiers in (11) use the ordinary tail inverse, with a late cutoff allowed as a parameter. This test compares actual values without any quotient or normalized phase. The fixed filters of Corollary 6 at integer times cannot pass this test. Indeed, for a nonzero filter $d^{-1}(|R(t)|)=t+o(1)$ by the same comparison on both sides using \cite[Lemma 3.1]{G}.

\subsection{A separated-time obstruction with varying indices}

Let $T$ be an increasing unbounded sequence of times with a positive lower bound on successive gaps, for instance a finite union of translates of the nonnegative integers. Suppose $b_n\to0$ is positive and there exist $t_n\in T$ tending to infinity and fixed $0<\alpha<\beta$ with
\begin{equation*}
d(t_n)^\beta\le b_n\le d(t_n)^\alpha
\end{equation*}
eventually. Then (11) fails. Indeed \cite[Lemma 3.1]{G} bounds $b_n$ strictly between $d(t_n+\epsilon)$ and $d(t_n-\epsilon)$ eventually for each fixed $\epsilon>0$ (use power $1/\alpha$ at the earlier time for the upper comparison). Hence $d^{-1}(b_n)=t_n+o(1)$. Vanishing increments would force $t_n$ eventually constant by uniform separation.

\medskip\noindent \textbf{Finite expressions.} Take finitely many nonzero filter types from Theorem 5, in absolute value, evaluated at times in $T$ tending to infinity with arbitrary relative ordering and repetitions. Allow fixed finite expressions built from these by addition, maximum, minimum, $K$ and the local square root of a product given by the least positive $s$ with $K(s,s)=K(b,c)$. Every such expression satisfies the displayed bounds for some selected input time. Indeed each leaf lies between $d(t)^2$ and $d(t)^{1/2}$ eventually. For a sum or maximum use the earlier of the two selected times, and for a minimum use the later. For $K$ use the later time: the product is bounded below by the corresponding power with exponents added and above by the factor at the later time for inputs below one. For the root halve the product exponents. Constant factors are absorbed by slightly widening the exponent bounds. Induction proves the assertion. This elementary argument does not cover arbitrary subtractions between branches or depth increasing with $n$.

\medskip\noindent \textbf{The three widths.} For $x=X(t)$ we have
\begin{equation*}
\frac{\log w(t)}{\log d(t-1)}\to1,\qquad
\frac{\log \tau(t)}{\log d(t-1)}\to2,\qquad
\frac{\log g(t)}{\log d(t-1)}\to\frac12.
\end{equation*}
Indeed put $y=X(t-1)=\log(x+q)$. For $C=A,B$, integration of $J_C(s)=O(1/s)$ gives $\log C'(s)=O(\log s)$. By (4) and $B'(x)=e^{-y}B'(y)$ we have $\log w(t)=-y+O(\log y)$. Likewise $d(t-1)\sim |p-q|e^{-y}A'(y)$ by the Abel derivative equation and integration as in Section 2.1, so $\log d(t-1)=-y+O(\log y)$. Now (6) and Theorem 7 give $\log\tau(t)=\log w(t)-\log x+O(1)$ and $\log g(t)=\log w(t)+\tfrac12\log x+o(1)$. Since $\log x\sim y$, the three limits follow.

For each width $b(t)$ of limiting exponent $\gamma$, and each $0<\eta<\gamma$, this gives
\begin{equation*}
d(t-1)^{\gamma+\eta}\le b(t)\le d(t-1)^{\gamma-\eta}
\end{equation*}
eventually. Thus $d^{-1}(b(t))=t-1+o(1)$ by the same comparison. The finite expressions above may mix all three widths with filter values whenever $T\cup(T-1)$ is uniformly separated, as happens for finitely many fixed phases. For expressions involving widths alone, no further assumption is needed because $T-1$ has the same gaps as $T$.

\section{Arbitrary relations on separated samples}

The preceding obstruction admits a different extension. The auxiliary structure in this section acts on \textbf{values} of the defect. The final inverse defect is applied externally. In particular the full transition on an unbounded ray is not assumed definable in this auxiliary structure.

Here $E$ denotes a set of samples, distinct from the maps $E_p,E_q$. In a polynomially bounded o-minimal expansion of the real field the growth condition below implies fast growth relative to every definable unary function. Friedman and Miller \cite{FM05} prove $d$-minimality after naming all relations on such a sequence. For the inverse defect we need more precise information about where large values lie. We first prove a two-sided estimate using the same input coordinate on both sides.

\medskip\noindent \textbf{Lemma 12 (power bounds for fast inputs).} Let $\mathcal R$ be a polynomially bounded o-minimal expansion of the real field. Let $E=\{e_1<e_2<\cdots\}$ tend to infinity with $e_1>1$ and $e_{j+1}/e_j^M\to\infty$ for every $M>0$. For each $\mathcal R$-definable $f:\mathbb R^k\to\mathbb R$ there are constants $R_0>1$ and $N\ge2$ such that every $y=|f(\mathbf a)|>R_0$, $\mathbf a\in E^k$, satisfies
\begin{equation*}
e_i^{1/N}\le y\le e_i^N \qquad\text{for some }e_i\text{ among the coordinates of }\mathbf a. \tag{12}
\end{equation*}
\medskip\noindent \emph{Proof.} We may treat strictly increasing tuples after separating the finitely many patterns of order and equality and identifying repeated coordinates. Arity zero is immediate by changing the cutoff.

\medskip\noindent \textbf{Uniform bounds on real fibers.} For a definable family $g(u,z)=|f(u,z)|$ there is an integer $\kappa\ge1$ and a definable threshold $\theta(u)$ such that $g(u,z)\le z^\kappa$ for $z>\theta(u)$. We give the argument for this uniform form of polynomial boundedness (see also \cite{vdDM} for the general theory).

By cell decomposition partition the parameter space into finitely many cells $\Gamma$ with continuous definable $b:\Gamma\to\mathbb R$ such that $g$ is continuous on $u\in\Gamma,\ z>b(u)$. Each cell is locally closed. Exhaust it by the compact sets
\begin{equation*}
\Gamma_z=\{u\in\Gamma:\|u\|\le z,\
\operatorname{dist}(u,\overline{\Gamma}\setminus\Gamma)\ge1/z,\ b(u)\le z-1\},\qquad z>1,
\end{equation*}
omitting the distance condition when the boundary difference is empty. The distance bound keeps all limit points in $\Gamma$, where $b$ is continuous. These sets increase and eventually contain each fixed $u\in\Gamma$. The maximum of $g(u,z)$ over $\Gamma_z$, set to zero for the empty set, is a definable unary function and hence polynomially bounded. Take the largest exponent over the finitely many cells. The initial cutoffs and the displayed exhaustion give the desired definable threshold.

\medskip\noindent \textbf{Claim (upper bound on sampled tuples).} For $k\ge1$ there are constants $R_0,N$ depending on $f$ such that
\begin{equation*}
|f(\mathbf a)|\le\max\{R_0,(\max_i a_i)^N\}\qquad(\mathbf a\in E^k).
\end{equation*}
Induct on $k$, writing $z=e_j$ for the largest entry and $u$ for the prefix. By induction $\theta(u)$ is bounded by a constant or a fixed power of $e_{j-1}$, and for an empty prefix it is constant. Thus $z>\theta(u)$ for all large $j$ independently of the prefix. Apply the real-fiber bound. There are only finitely many remaining tuples, proving the claim. The same argument shows that every definable threshold on the prefix is eventually smaller than $z^\delta$ for any fixed $\delta>0$, since $e_j/e_{j-1}^M\to\infty$ for every $M>0$.

\medskip\noindent \textbf{Two-sided bound.} Induct once more on arity. By o-minimality $g_\infty(u)=\lim_{z\to\infty}g(u,z)$ exists in $[0,\infty]$. On its finite locus take a definable threshold after which $|g(u,z)-g_\infty(u)|<1$. All sufficiently large last entries exceed it by the claim, extending the threshold by zero elsewhere. Apply the induction hypothesis to $g_\infty$ extended by zero off this locus. For large values of $g_\infty$ the selected coordinate $e_i$ must also be large. Replacing its exponent $N$ by $2N$ absorbs the additive error of one in both inequalities. Bounded values require only a larger cutoff.

On the infinite locus take a definable $S(u,v)$ with $g(u,z)>v$ for all $z>S(u,v)$, extending by zero elsewhere. Such thresholds may be chosen by definable choice in the real field expansion. The uniform real-fiber bound applied to $S$ gives $S(u,v)\le v^\kappa$ for $v>\theta(u)$ with $\kappa\ge1$. Take $v=z^{1/(2\kappa)}$. The claim ensures $v>\theta(u)$ eventually, so $S(u,v)\le\sqrt z<z$ and $g(u,z)>z^{1/(2\kappa)}$. The upper bound uses the same coordinate $z$. Enlarge the constants over the finitely many patterns to obtain (12).\unskip\nobreak\hfill\ensuremath{\square}

\medskip\noindent \textbf{Theorem 13 (localization after inverse defect).} Let $T=\{t_i\}$ be as in Section 7.2, with $t_1$ in a tail on which $d$ is strictly decreasing and $0<d<1$. Expand any $\mathcal R$ as in Lemma 12 by all subsets of all finite powers of $\{d(t_i)\}$. Let $Y\subset(0,\infty)$ be definable in this expansion with empty interior. Then there are $0<\alpha<\beta$ such that for all sufficiently small $b\in Y$,
\begin{equation*}
d(t_i)^\beta\le b\le d(t_i)^\alpha\quad\text{for some }i .
\end{equation*}
In particular
\begin{equation*}
\operatorname{dist}(d^{-1}(b),T)\longrightarrow0
\quad (b\downarrow0,\ b\in Y).
\end{equation*}
No sequence $b_n\to0$ selected from $Y$, definably or otherwise, passes (11).

\medskip\noindent \emph{Proof.} Put $e_i=1/d(t_i)$. The full power separation in Section 1 gives $e_{i+1}/e_i^M=d(t_i)^M/d(t_{i+1})\to\infty$ for every $M>0$. Inversion transfers the auxiliary expansion to the one naming all relations on $E=\{e_i\}$.

\medskip\noindent \textbf{Verifying the hypothesis of \cite[Theorem A]{FM}.} For every base-definable $f:\mathbb R^k\to\mathbb R$, the closure of $f(E^k)$ has empty interior. Otherwise choose $c$ and $\delta>0$ with $(c-\delta,c+\delta)$ in that closure. Define $\chi(\mathbf a)=1/|f(\mathbf a)-c|$ when $f(\mathbf a)\ne c$ and zero otherwise. The values of $f$ in $(c,c+\delta)$ are dense there, so $\chi(E^k)$ is dense in $(1/\delta,\infty)$. By Lemma 12 all its sufficiently large values lie in the union of the bands $[e_i^{1/N},e_i^N]$ for one fixed $N$. For every sufficiently large $i$, $e_{i+1}>e_i^{N^2}$, leaving the nonempty open gap $(e_i^N,e_{i+1}^{1/N})$ disjoint from all the bands. This contradicts density.

\medskip\noindent \textbf{Reduction to base-definable images.} We use the decomposition in the proof of \cite[Theorem A, p. 58]{FM}. Closure under Boolean operations and projection, together with the finite decomposition there, expresses every unary definable set as a finite union of pieces from the authors' one-dimensional class. Each piece with empty interior lies in $\overline{f(E^k)}$ for some base-definable $f$. Apply this to $Y^*=\{1/b:b\in Y\}$. Inversion is a homeomorphism on the positive ray, so $Y^*$ has empty interior. Every piece therefore has empty interior, and $Y^*$ is contained in a finite union of such closures.

\medskip\noindent \textbf{Localization.} Apply Lemma 12 to these finitely many maps with common enlarged constants. The bands are closed and locally finite because $e_i^{1/N}\to\infty$, so taking closures preserves the bound above $R_0$. Inverting gives the stated inequalities with $\alpha=1/N$, $\beta=N$. The selected $t_i$ must tend to infinity as $b\downarrow0$. Section 7.2 gives both conclusions.\unskip\nobreak\hfill\ensuremath{\square}

The same proof works for samples $s_i$ satisfying $d(t_i)^\beta\le s_i\le d(t_i)^\alpha$ with fixed positive exponents, one sample per time. Their reciprocals are eventually fast and the exponents compose. This includes a single nonzero filter type of Theorem 5 or the absolute drift remainder of \cite[Lemma 3.1]{G}. The three limits in Section 7.2 give the same conclusion for any one of $w(t_i),\tau(t_i),g(t_i)$, using the shifted times $t_i-1$. One may even choose among those three widths separately at each index, since a common pair of power bounds exists. Naming all three at every index simultaneously would require a separate argument.

For instance, take $\mathcal R=\mathbb R_{\mathrm{an}}$. Any countable range obtained by applying a fixed globally subanalytic partial map to finitely many defect samples is covered, including maps with poles and cancellations. More generally the conclusion allows quantification in the auxiliary expansion as long as the resulting unary set has empty interior, which is automatic for a countable range. In contrast to the countable-closure conclusion of \cite[Theorem 3.2]{G}, the conclusion controls the actual times obtained after inversion. The restriction to a thin range matters: the auxiliary real field alone admits arbitrary real inputs, and the theorem makes no assertion about arbitrary selections from an interval.

\section{What remains open}

The higher-order expansion and the Gaussian comparisons answer the two local questions of Section 1.2. Neither yields a selection of moving times with the range of limiting displacements required by Theorem 4. For unequal analytic coordinates the following two formulations of the multiplication problem remain open in general.

\begin{enumerate}
\item \textbf{Displacements.} Can one construct a definable sequence $s_i$ with $0<s_i-t_i\le\tau(t_i)$ such that the cluster set of $(s_i-t_i)/\tau(t_i)$ contains a nonempty open interval, without first assuming multiplication?
\item \textbf{Topology.} Can one define a set that is dense and codense in a nonempty open interval, as in \cite[Theorem 7.1]{G}?
\end{enumerate}

Theorems 4 and 11 require nonconstant limiting drift and do not cover smooth transitions with constant drift. In the analytic case, Theorem 11 allows one equivalently to seek a slow clock. Even a bounded continuous definable function with vanishing unit increments whose integer translates fail to be uniformly Cauchy on $[0,1]$ would suffice. Theorem 13 imposes a restriction on any successful clock $F$. For each fixed auxiliary structure and empty-interior set $Y$ as in that theorem, $d(F(n))$ must lie outside $Y$ for infinitely many integers $n$. Otherwise its tail would pass (11) in violation of Theorem 13. This argument concerns separated samples. Whether the full graph of $H$ supplies the required moving phases remains unresolved.

\section*{AI assistance}
OpenAI ChatGPT (GPT-6.3 Astra) developed the arguments and drafted and revised the manuscript. Google Gemini 3.1 Pro and Anthropic Claude Opus 5.6 reviewed an earlier draft of the results on filters, Gaussian windows and affine limits. Claude Opus 5.6 also compared that draft with the earlier halving-scale manuscript. Claude Opus 5.6 suggested the finite-regularity refinement, the arithmetic distinction for filter data, the real-node example, and the general type A formulation of the sequence argument. Gemini and Claude also reviewed successive drafts, including the uniform periodic limit and the localization theorem. Claude Opus 5.6 suggested the reciprocal argument verifying the hypothesis of \cite[Theorem A]{FM}, the extension to the three widths and the example following Corollary 10. The presentation of Theorem 7 and the scope statements in Sections 5, 7 and 9 were revised in response to feedback on an earlier draft. Claude Opus 5.6 suggested making the mixed-base coordinate change explicit and citing the successive-difference bound in \cite{J1}.
\end{document}